\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=23mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,enumitem}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype}
\usepackage{titlesec}
\definecolor{ink}{HTML}{154F5D}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Wentao Meng (contributor)}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.7em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{2ex}{1ex}
\titlespacing*{\subsection}{0pt}{1.4ex}{.75ex}
\setlist{itemsep=.25em,topsep=.25em,leftmargin=1.6em}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{prop}{Proposition}

\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\tail}{\overline\Phi}
\newcommand{\ph}{\varphi}
\newcommand{\RR}{\mathbb R}
\newcommand{\FDP}{\mathrm{FDP}}
\newcommand{\FDR}{\mathrm{FDR}}
\DeclareMathOperator{\sgn}{sgn}
\numberwithin{equation}{section}
\author{Wentao Meng \\ {\small Contributor \quad \href{https://orcid.org/0009-0009-7776-1266}{ORCID 0009-0009-7776-1266}}}
\date{15 December 2026}
\title{\vspace{-19mm}\bfseries\color{ink}A uniform small-level bound for Gaussian Simes tests and the worst false discovery rate with arbitrary alternatives}
\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
We bound the rejection probability of Gaussian Simes tests by $q+O(q^{3/2}\sqrt{\log(e/q)})$, uniformly in the number of tests, the correlation matrix, the weights and the choices of one-sided or two-sided testing. The proof combines a monotone enlargement of threshold events with a constrained distribution on pairs of directions and a two-dimensional Gaussian section estimate. For the Benjamini--Hochberg procedure with $n$ Gaussian true nulls and $s$ unrestricted alternative $p$-values, we obtain the uniform leading term $aH_K$ for the worst false discovery rate, where $a=nq/(n+s)$, $K=\lfloor\min(s+1,1/a)\rfloor$ and $H_K$ is a harmonic number. Maximization also over $n,s$ gives $q\log(1/q)+O(q)$. The lower construction allows alternatives to depend on the observed nulls.
\end{abstract}

\section{Results}
Let $G$ be standard Gaussian in an arbitrary finite dimension, $v_1,\dots,v_n$ unit vectors and $X_i=v_i^\top G$. This includes every positive semidefinite correlation matrix. Write $\ph$ and $\tail$ for the standard normal density and survival function. For each $i$ choose in advance one of
\[
 P_i=\tail(X_i),\qquad P_i=\tail(-X_i),\qquad P_i=2\tail(|X_i|).
\]
Let $w_i>0$ with $\sum_iw_i=1$ and set $r_S=\sum_{i\in S}w_i$. We study the weighted rejection event
\[
 E_q=\{\exists S\ne\varnothing:\ \max_{i\in S} P_i\le q r_S\}.
\]
In particular equal weights give the Simes test \cite{simes}. Define $\Delta(x)=\sqrt{x\log(\ee/x)}$ for $0<x\le1$. All constants $C$ below are absolute and can change from line to line.

\begin{theorem}\label{main}
For every such family and $0<q<1$,
\begin{equation}\label{bound}
 \Pp(E_q)\le q+Cq\Delta(q).
\end{equation}
Consequently the supremum of the rejection probability divided by $q$ tends to one as $q\downarrow0$, allowing the entire family to vary with $q$.
\end{theorem}
One test attains $q$. The remainder permits the possibility that the two-sided Simes inequality at a fixed level fails in some dimension.

Now adjoin $s$ arbitrary $p$-values, which may be functions of all the Gaussian null data. With $m=n+s$, the Benjamini--Hochberg (BH) rule \cite{bh} takes the largest $r$ with $P_{(r)}\le rq/m$ and rejects the first $r$, or makes no rejections if no rank passes. Write $\FDP$ for the fraction of rejected hypotheses that are true nulls, defined to be zero for no rejections, and $\FDR=\E\FDP$. Given the choices of sides, let $W_{n,s}(q)$ denote the supremum of the FDR over Gaussian correlations and laws of the alternatives.

\begin{theorem}\label{bhthm}
For $n\ge1,s\ge0$, set
\[
 a=nq/m,\qquad B=\min\{a(s+1),1\},\quad
 K=\lfloor\min\{s+1,1/a\}\rfloor,\qquad H_K=\sum_{j=1}^K1/j .
\]
Then
\begin{equation}\label{bhbound}
 aH_K-a^2K\le W_{n,s}(q)\le aH_K+C a\Delta(B).
\end{equation}
In particular $W_{n,s}(q)/(aH_K)\to1$ uniformly as $q\downarrow0$. Also,
\[
 \sup_{n\ge1,\,s\ge0}W_{n,s}(q)=q\log(1/q)+O(q).
\]
\end{theorem}

\subsection{Related work and scope}
Zhang \cite{zhang} establishes exact two-sided control at sufficiently small levels in any fixed dimension and in several sparse and block settings. Wei \cite{wei} obtains a dimension-free $eq$ control of the two-sided Simes probability and proves the order $q\log(1/q)$ for worst-case BH with unrestricted alternatives. His supplement gives more precise asymptotics under growth or dependence conditions. We seek the leading constants uniformly and keep the integer effect of finitely many alternatives. For the one-sided setting see also Lyu and Wang \cite{lyu}. Our lower bound uses the minimum-null construction of Su \cite{su} and allows data-dependent alternatives. For a fully jointly Gaussian vector with fixed means, our upper bound applies but the lower construction need not be feasible. The rates conjectured in that model by Lei \cite{lei} remain a separate question.

For directions with nonnegative mutual inner products, a monotone conditional argument suffices. We enlarge each candidate event so that most of its directions admit such an argument. A convex minimization on pairs provides a linear comparison on the entire enlargement. We then use the idea of nested convex sets and Gaussian sections in Wei \cite{wei}, adding a two-dimensional estimate to sum over an unbounded number of possible thresholds. A final area argument preserves the harmonic number for finite $s$.

\section{Enlarging threshold events}\label{cones}
Reverse each left-sided direction in advance. For sufficiently small levels, consider a finite family of candidates $(S,\sigma,u)$, where $S$ is nonempty, $\sigma_i$ is the positive sign for one-sided tests and either sign for two-sided tests, and $t=\tail^{-1}(u)\ge24$. Set
\[
 e_i=\sigma_i v_i,\qquad
 t_i=\begin{cases}t&\text{one-sided},\\ \tail^{-1}(u/2)&\text{two-sided},\end{cases}
 \qquad H=\{g:e_i^\top g\ge t_i,\ i\in S\}.
\]
All candidates are fixed before observing $G$. There may be several thresholds for the same directions. For each candidate write
\[
 b_i=w_i/r_S,\qquad \rho_{ij}=e_i^\top e_j,\qquad
 d_{ij}=(1-t^2\rho_{ij})_+ \quad(i,j\in S).
\]
All pairs are ordered. A symmetric probability array $\alpha$ is nonnegative with total sum one and marginals $\mu_i=\sum_j\alpha_{ij}$. Let $\delta$ be the largest number in $(0,1]$ for which such an array satisfies
\begin{equation}\label{defect}
 \mu_i\le b_i/\delta,\qquad
 \alpha_{ij}\le d_{ij}b_i b_j/\delta^2 .
\end{equation}
Use zero if infeasible. Compactness gives attainment when positive. Moreover $\delta=0$ exactly when all $d_{ij}=0$, since any positive $d_{ij}$ admits a symmetric array concentrated on $(i,j),(j,i)$ for small $\delta$. Fix $\varepsilon=1/20$ and $F(\rho)=\rho+\varepsilon|\rho|$.

\begin{lemma}\label{cover}
For each candidate one can select $T\subseteq S$ beforehand so that the polyhedron
\[
 H^+=H+\left\{\sum_{i\in T}\lambda_i e_i:\lambda_i\ge0\right\}
\]
has the following properties.
\begin{enumerate}
\item On $H^+$,
\begin{equation}\label{mass}
 \sum_{j\in T:\ e_j^\top g\ge t_j} b_j\ge 1-4\delta .
\end{equation}
For $i\in T$, the conditions $g\in H^+$ and $e_i^\top g\ge t_i$ persist under $g\mapsto g+h e_i$ for $h\ge0$.
\item If $\delta>0$ one can also fix a symmetric probability array with
\begin{equation}\label{coupling}
 \mu_i\le b_i/\delta,\quad
 \alpha_{ij}\le (1+d_{ij})b_i b_j/\delta^2,\quad
 \sum_{ij}\alpha_{ij}F(\rho_{ij})\le(1+\varepsilon)/t^2
\end{equation}
whose mean direction $Z=\sum_i\mu_i e_i$ satisfies $Z^\top g\ge t$ on $H^+$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $\delta=0$ take $T=S$. All inner products are positive. Assume $\delta>0$.

\paragraph{Saturated rows.}
Multiply an optimizing array in \eqref{defect} by $\delta^2$ to obtain $A$. Its row sums are at most $\delta b_i$ and entries at most $d_{ij}b_i b_j$. Discard the saturated rows, whose combined $b$-mass is at most $\delta$, and call the remaining index set $T_0$. For $i,j\in T_0$ we have $A_{ij}=d_{ij}b_i b_j$. Indeed if $\delta<1$ and the entry were slack, one could increase both symmetric entries slightly without exceeding either row constraint. Taking the square root of the new total as the new parameter and normalizing the array would contradict maximality. When $\delta=1$ all rows are saturated. Thus
\begin{equation}\label{row}
 \sum_{j\in T_0} b_j d_{ij}\le\delta \qquad (i\in T_0).
\end{equation}

\paragraph{A direction preserved by translations.}
The compact convex set in \eqref{coupling} is nonempty, since positive entries of the original optimizing array occur only for $\rho_{ij}<1/t^2$. Choose an array in this set minimizing $\|Z\|^2$. We claim that
\begin{equation}\label{negative}
 \sum_{i:Z^\top e_i<0} b_i\le2\delta .
\end{equation}
Otherwise set $a_i=Z^\top e_i$ and choose a probability distribution $\nu$ supported on $a_i<0$ with
\[
 \mu_i/2\le\nu_i\le b_i/(2\delta)\quad(a_i<0).
\]
The lower bounds sum to at most $1/2$ and the upper bounds to more than one. Write $z=-\sum_i\nu_i a_i>0$ and $Q=\sum_i\mu_i(-a_i)_+$, so $Q\le2z$.

Reweight the product $\nu_i\mu_j$ by $(1+\varepsilon\sgn\rho_{ij})^{-1}$, normalize and average with its transpose. Call the resulting array $\alpha'$ with mean direction $Z'$. Before symmetrization, the factor relative to the product lies in $[1/K_0,K_0]$, where $K_0=21/19$. Its symmetrized marginals are at most $3K_0 b_i/(4\delta)\le b_i/\delta$ and its entries at most $K_0 b_i b_j/(2\delta^2)$. The expectation of $F$ has the sign of $\sum_{ij}\nu_i\mu_j\rho_{ij}=-z$. Hence $\alpha'$ is feasible. Bounding positive contributions by $K_0$ and negative ones with factor $1/K_0$ gives
\[
 Z^\top Z'\le
 \tfrac12\{K_0(\|Z\|^2+Q)-K_0^{-1}(Q+z)\}
 \le\tfrac{K_0}{2}\|Z\|^2+(K_0-3/(2K_0))z<\|Z\|^2 .
\]
Moving a short distance from $\alpha$ towards $\alpha'$ would decrease the squared norm. This proves \eqref{negative}.

\paragraph{Mass remaining.}
Take $T=T_0\cap\{i:Z^\top e_i\ge0\}$, discarding at most $3\delta$ mass in total. The enlargement is a linear projection of a polyhedron, hence measurable. The inequality $Z^\top g\ge t$ on $H$ persists under all allowed translations. If $g=g_0+\sum_{i\in T}\lambda_i e_i$, $g_0\in H$, and $\Lambda=\sum_i\lambda_i>0$, each $j\in T$ falling below threshold satisfies
\[
 \sum_{i\in T}\lambda_i d_{ij}
 \ge\Lambda-t^2\sum_{i\in T}\lambda_i\rho_{ij}>\Lambda .
\]
By \eqref{row} the total $b$-mass of such $j$ is at most $\delta$. This proves \eqref{mass}, with the case $\Lambda=0$ immediate. The persistence for an individual direction follows from the definition.
\end{proof}

\subsection{Allocation to individual coordinates}
Suppose $u\le b r_S$ for every candidate. Write $E^+$ for the union of all enlargements and $\delta_*(g)$ for the largest $\delta$ among enlargements containing $g$, with empty maximum zero. For each $i$ let $R_i(g)$ be the largest $r_S$ among candidates with
\begin{equation}\label{eligible}
 i\in T,\qquad g\in H^+,\qquad e_i^\top g\ge t_i,
\end{equation}
again using zero for an empty set. For a covering candidate with maximal $r_S$, every eligible $i$ has $R_i=r_S$. Thus \eqref{mass} implies
\begin{equation}\label{allocation}
 \ind_{E^+}\le\sum_iw_i\frac{\ind_{\{R_i>0\}}}{R_i}+4\delta_*,
\end{equation}
where a zero numerator gives a zero summand. Condition on the projection onto $v_i^\perp$ and also on the sign of $X_i$ for a two-sided test. Then $P_i$ is still uniform. As $P_i$ decreases, all previously eligible candidates stay eligible. In the two-sided case the observed sign must agree with every eligible $\sigma_i$. Consequently $R_i$ is nonincreasing in $P_i$, and if positive then $P_i\le bR_i$. If its positive interval has length $l>0$, then $R_i\ge l/b$ almost everywhere there by approaching the right endpoint. Therefore
\begin{equation}\label{good}
 \E[\ind_{\{R_i>0\}}/R_i]\le b .
\end{equation}

This argument alone gives a rank-dependent bound. For candidates with all signed inner products nonnegative one may use $T=S,H^+=H$ with no loss. With $u=qr_S$ and positive thresholds, their union has probability at most $q$. In a representation of rank $d$ let $c=\tail^{-1}(q)>0$, using $c=\tail^{-1}(q/2)$ if every test is two-sided. A successful candidate with some negative inner product has $2c\le(e_i+e_j)^\top G\le\sqrt2\|G\|$. Thus
\[
 \Pp(E_q)\le q+\Pp(\chi_d^2\ge 2c^2).
\]
For fixed $d$ the remainder is $O_d(q^2\log^{d/2}(1/q))$ by the Gaussian tail bounds below. We next remove the rank dependence.

\section{First exits from nested convex sets}\label{layers}
Let $\RR^d=C_0\supseteq C_1\supseteq\cdots\supseteq C_J$ be symmetric convex Borel sets and $D_j=C_{j-1}\setminus C_j$. Estimates of sums over exits extend to subsequences by enlarging each retained layer to absorb preceding skipped layers. This preserves all upper bounds for nonnegative summands.

\subsection{One-dimensional sections}
Fix a unit vector $V$ and $Y=V^\top G$. Suppose $h_j(Y)$ are nonnegative weights of expectation one, under which $|Y|$ is stochastically nondecreasing in $j$. Then
\begin{equation}\label{one}
 \sum_{j=1}^J\E[h_j(Y)\ind_{\{G\in D_j\}}]\le1 .
\end{equation}
Indeed the Gaussian section probability $\Pp(G\in C\mid Y=y)$ is even and log concave in $y$ by Pr\'ekopa's marginal theorem \cite{prekopa}, using integration over the orthogonal complement. For a zero-dimensional complement take the indicator itself. This function is nonincreasing on $[0,\infty)$. Writing $P_j$ for the weighted probability, the sum equals
\[
 P_1(C_0)-P_J(C_J)+\sum_{j=1}^{J-1}\{P_{j+1}(C_j)-P_j(C_j)\}\le1 .
\]
In particular take $(Y-c_j)_+$ or $(|Y|-c_j)_+$, each normalized by its mean, for nondecreasing $c_j\ge0$. On the shared positive support the likelihood ratio for a larger cutoff is increasing with height, giving the required stochastic ordering. This is the one-dimensional first-exit method of \cite{wei}.

\begin{lemma}\label{rough}
For $0<b<1$, outside an event of probability at most $Cb^2$, simultaneously for every $z\ge2$,
\begin{equation}\label{roughline}
 N(z)=\sum_iw_i\ind_{\{|X_i|\ge z\}}\le\tail(z)/b^2.
\end{equation}
\end{lemma}
\begin{proof}
Let $c(z)=z-1/z$ and let $M_z$ be the $w_i$-weighted sum of $(|X_i|-c(z))_+$ normalized by its common mean. The sets $\{M_z<H\}$ are symmetric convex. At increasing grid points intersect these sets cumulatively. On first exit $M_z\ge H$, so \eqref{one} for each coordinate, followed by averaging, gives $\Pp(\max M_z\ge H)\le1/H$. Dense grids and approximation from below in $H$ suffice for the supremum by continuity. We use
\begin{equation}\label{mills}
 \frac{z}{1+z^2}\ph(z)\le\tail(z)\le\frac{\ph(z)}z,\qquad
 \E(Y-c)_+\le\ph(c)/c^2 \quad (z,c>0).
\end{equation}
The last bound follows by integrating $u\ph(c+u)$ over $u>0$. Hence $\E(|Y|-c(z))_+\le C\tail(z)/z$. Since $M_z\ge N(z)/(C\tail(z))$, the result follows.
\end{proof}

\subsection{Two-dimensional sections}
For a fixed plane $L$ put $f_j(y)=\Pp(y+G_\perp\in C_j)$ for $y\in L$, where $G_\perp$ is standard Gaussian on $L^\perp$. The functions are even, log concave and nonincreasing in $j$.

\begin{lemma}\label{sections}
Suppose $0<t_1\le\cdots\le t_J$ and $\Pp(G\in C_{j-1})\ge3/4$ for every $j$. For fixed $v,u\in L$, put $y_j=t_jv+u/t_j$. If $t_1\ge16\|u\|$, then
\begin{equation}\label{sectionbound}
 \sum_{j=1}^J\{f_{j-1}(y_j)-f_j(y_j)\}
 \le1+8\log 4\,\|u\|/t_1\le2 .
\end{equation}
\end{lemma}
\begin{proof}
For $j<J$ the integral of $f_j$ against standard Gaussian measure on $L$ is at least $3/4$. Thus $f_j(h)\ge1/4$ for $\|h\|\le1/4$. Otherwise the convex superlevel set $\{f_j>1/4\}$ excludes such a point and has Gaussian measure at most $\Phi(1/4)<0.60$ by separation. The integral would then be at most $0.60+0.40/4<3/4$. Log concavity along rays gives
\[
 \log f_j(h)\ge\log f_j(0)-4(\log4)\|h\|\qquad(\|h\|\le1/4).
\]
For $s=t_j,t=t_{j+1}$ use
\[
 sv+u/s=\frac{s}{t}(tv+u/t)+\left(1-\frac{s}{t}\right)(1/s+1/t)u .
\]
The last point has norm at most $1/4$. Since $f_j$ is maximal at zero, log concavity and $1-\exp(-a)\le a$ give
\[
 f_j(y_{j+1})-f_j(y_j)
 \le4(\log4)\|u\|(1-s/t)(1/s+1/t)
 \le8(\log4)\|u\|(1/s-1/t).
\]
This holds trivially when $f_j(y_{j+1})=0$. Telescope as in the one-dimensional argument to obtain \eqref{sectionbound}.
\end{proof}

\section{Summing the cost of enlargement}\label{pairs}
For two fixed signed directions let $Y_1,Y_2$ be their Gaussian projections with correlation $\rho$, possibly degenerate. Write $p(t)=\tail(t)$, $A=t^2|\rho|$ and let $L\ge1$. Define
\begin{equation}\label{charge}
 U_t=\left(2+t\left(\frac{Y_1+Y_2}{2}-t\right)-\frac{t^2}2 F(\rho)\right)_+,\quad
 \widetilde U_t=U_t\ind_{\{\max_i t(Y_i-t)\le L+A\}}.
\end{equation}
The correction $t^2(F(\rho)-\rho)=\varepsilon A$ is positive for both signs of nonzero $\rho$.

\begin{lemma}\label{pair}
In the nested sets of Section~\ref{layers}, suppose the $t_j\ge24$ are nondecreasing and the sets before each exit have probability at least $3/4$. Then
\begin{equation}\label{pairbound}
 \sum_j(2+t_j^2|\rho|)\frac{\E[\ind_{\{G\in D_j\}}\widetilde U_{t_j}]}{p(t_j)^2}
 \le C(L+1).
\end{equation}
\end{lemma}
\begin{proof}
Group the layers by $\ell\le A<\ell+1$ for integers $\ell\ge0$. We estimate the sum without the multiplier $2+A$ within each group.

\paragraph{Small $t$ or strong correlation.}
First retain $t\le256(L+\ell+4)$ or $|\rho|\ge1/2$. For $\rho=-1$ the charge vanishes. Otherwise write $(Y_1+Y_2)/2=\sigma Y$ with $\sigma^2=(1+\rho)/2$ and $Y$ standard normal. Set $a=1+F(\rho)/2\in[21/40,61/40]$. Then $U_t=t\sigma(Y-c_t)_+$ with $c_t=(at-2/t)/\sigma$ increasing in $t$. By \eqref{mills},
\[
 \frac{\E U_t}{p(t)^2}
 \le Ct\exp\left(t^2-\frac{(at-2/t)^2}{1+\rho}\right)
 \le Ct\exp(-\varepsilon A/2).
\]
Indeed the exponent equals
$(-\varepsilon A-t^2F(\rho)^2/4+4a-4/t^2)/(1+\rho)$.
For $\rho\ge-1/2$ the positive part is uniformly bounded, and for $\rho<-1/2$ we have $t^2F(\rho)^2/4\ge24^2(19/40)^2/4>4a$. If $|\rho|\ge1/2$ then $t\le\sqrt{2(\ell+1)}$. The mean ratio is thus at most $C(L+\ell+4)\exp(-\varepsilon\ell/2)$. Discard the truncation and use \eqref{one} for $U_t/\E U_t$ to sum this bound.

\paragraph{Remaining layers.}
Now $|\rho|<1/2$. In orthonormal coordinates on the span of the two directions let $M$ map the plane coordinates to $(Y_1,Y_2)$. The eigenvalues of $MM^\top$ are $1\pm\rho$, so $\|M^{-1}\|\le\sqrt2$. Change variables within each layer to
\[
 Y_i=t+s_i/t,\qquad h=4+s_1+s_2-t^2 F(\rho).
\]
In the contributing region $s_i\le L+\ell+1$ and $h\ge0$. Thus $|s_i|\le3(L+\ell+4)$ and $\widetilde U_t=h/2$. The joint density times the Jacobian, divided by $p(t)^2$, is bounded by
\begin{equation}\label{density}
 C\exp\left(\frac{t^2\rho-s_1-s_2}{1+\rho}\right)
 \le C\exp(-\varepsilon\ell/2)\exp(-h/2).
\end{equation}
Here \eqref{mills} absorbs $t^{-2}$, a nonpositive quadratic exponent in $s_i$ was discarded, and $t^2\rho-s_1-s_2=4-\varepsilon A-h$.

For fixed $s_1,s_2$ the plane coordinate has the form in Lemma~\ref{sections}, with
$v=M^{-1}(1,1)^\top$, $u=M^{-1}(s_1,s_2)^\top$ and $\|u\|\le6(L+\ell+4)$. Thus the sum of conditional exit probabilities is at most two. To handle dependence of $h$ on the layer, put $h_0=4+s_1+s_2-\ell(\sgn\rho+\varepsilon)$. Since $|h-h_0|\le2$, a common envelope for $h\ee^{-h/2}\ind_{\{h\ge0\}}$ is
$C(2+|h_0|)\ee^{-h_0/2}\ind_{\{h_0\ge-2\}}$.
At each $h_0$ the possible $s_1$ range has length at most $6(L+\ell+4)$ and the envelope is integrable in $h_0$. Integration in \eqref{density} gives the same bound $C(L+\ell+4)\exp(-\varepsilon\ell/2)$ as before. Multiplying by $\ell+3$ and summing over $\ell$ proves \eqref{pairbound}.
\end{proof}

\begin{prop}\label{bad}
For any finite family with $u\le b r_S$ and $b$ sufficiently small, the enlargements in Lemma~\ref{cover} satisfy, for $b\le z\le1$,
\begin{equation}\label{union}
 \Pp(\delta_*\ge z)\le Cb^2\log(\ee/b)/z^2 .
\end{equation}
Moreover $\Pp(E^+)\le2b$ and $\E\delta_*\le Cb\Delta(b)$.
\end{prop}
\begin{proof}
For every candidate with $\delta\ge z$, take the array and direction of Lemma~\ref{cover}. Its enlargement is contained in $\{|Z^\top G|\ge t\}$. Sort these comparisons in increasing $t$, breaking ties arbitrarily, and successively intersect the slabs $|Z^\top G|<t$. Stop at the first step leaving less than $3/4$ probability, including that step, or exhaust the list.

Consider a first exit on a sample satisfying \eqref{roughline}. Choose a global sign so that $Z^\top G\ge t$, multiplying every $e_i$ by that sign. Pair correlations are unchanged. Use $\alpha$ to average over an ordered pair of projections $(Y_1,Y_2)$ at this fixed sample. By \eqref{coupling} and \eqref{roughline}, either endpoint satisfies
\[
 \Pp_{\rm pair}\{t(Y_i-t)>v\}\le
 \frac{p(t+v/t)}{\delta r_S b^2}\le\frac{\ee^{-v}}{zb}\quad(v\ge0).
\]
Here $p(t+v/t)\le p(t)e^{-v}$ by translating the normal density. Furthermore $\E_{\rm pair} U_t\ge 2-(1+\varepsilon)/2$ by convexity. Take $L=8\log(8/b)$. If the pair is truncated, $s_*=\max_i t(Y_i-t)>L+A$ and $U_t\le2+2s_*$. The tail integral gives
\[
 \E_{\rm pair}(U_t-\widetilde U_t)\le4(L+2)\ee^{-L}/(zb)<1/4 .
\]
Thus, evaluating the charge separately for each pair,
\begin{equation}\label{payment}
 1\le\sum_{ij}\alpha_{ij}\widetilde U_t
 \le\frac{b^2}{z^2p(t)^2}\sum_{i,j\in S}w_iw_j(2+t^2|\rho_{ij}|)\widetilde U_t.
\end{equation}
The last step uses $p(t)=u\le b r_S$.

Retain the exit indicators in \eqref{payment}, sum over both global signs and integrate, dropping the good-sample restriction on the nonnegative right side. For fixed ordered indices and fixed actual signs at both endpoints use Lemma~\ref{pair} on the subsequence involving them. Their correlation is fixed throughout and there are at most four sign pairs. Since $\sum_{ij}w_iw_j=1$, adding back the exceptional probability from Lemma~\ref{rough} gives at most $Cb^2+Cb^2(L+1)/z^2$ for exiting. If we stopped early this estimate is at least $1/4$, so multiplying it by four controls the whole union as well. This proves \eqref{union}.

With $z_0=\Delta(b)$, using $\{\delta_*>0\}\subset E^+$ and integrating \eqref{union} above $z_0$ gives
\[
 \E\delta_*\le z_0\Pp(E^+)+C b^2\log(\ee/b)/z_0
 = z_0\Pp(E^+)+C b z_0.
\]
Taking expectations in \eqref{allocation} and applying \eqref{good} gives $\Pp(E^+)\le b+4z_0\Pp(E^+)+C' b z_0$. For sufficiently small $b$ this first yields $\Pp(E^+)\le2b$ and then the claimed expectation bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Take $u=qr_S$ and $b=q$ for all subsets and sign choices. Since $E_q\subseteq E^+$, combine \eqref{allocation}, \eqref{good} and Proposition~\ref{bad}. This proves the small-$q$ claim. Increase the constant for the remaining levels.
\end{proof}

\section{Harmonic numbers for a finite number of alternatives}
Write $\tau=q/(n+s)$. If BH rejects $k\ge1$ true nulls and $j$ alternatives then those nulls satisfy $P_i\le(k+j)\tau$, and $\FDP=k/(k+j)$. Thus $\FDP\ge x>0$ requires a candidate with
\begin{equation}\label{oracle}
 u=(k+j)\tau,\qquad 0\le j\le s,\qquad x\le k/(k+j).
\end{equation}
This necessary comparison appears in the finite-alternative analysis of \cite{lyu,wei}. Integrating a continuous $1/x$ bound can lose the constant for fixed $s$. We keep the integer restrictions.

\begin{lemma}\label{area}
Let $M(u,x)$ on $u>0,\ 0<x\le1$ be measurable, separately nonincreasing and valued in $\{0,\ldots,n\}$. Suppose $M=k>0$ implies $u\le d_k(x)=\min\{k+s,\lfloor k/x\rfloor\}$. Then
\[
 \int_0^1\int_0^\infty\frac{\ind_{\{M(u,x)>0\}}}{M(u,x)}\dd u\dd x\le H_{s+1}.
\]
\end{lemma}
\begin{proof}
The downward closed sets $S_k=\{(u,x):u\le d_k(x)\}$ increase with $k$. Their vertical heights are $f_k(u)=\min(1,k/\lceil u\rceil)\ind_{\{u\le k+s\}}$. For any downward closed $A\subseteq S_{k+1}$ of height $h(u)$ we claim
\begin{equation}\label{peel}
 |A\cap S_k|\ge \frac{k}{k+1}|A|.
\end{equation}
On $k<u\le k+s$ the intersection height is at least $kh(u)/(k+1)$ by the same inequality for $f_k$ versus $f_{k+1}$. On $0<u\le k$ the full $h$ survives. Since $h$ is nonincreasing the surplus there is at least $k\int_{k+s}^{k+s+1}h(u)\dd u/(k+1)$, covering the loss in the final unit interval. This also works for $s=0$.

If the largest value of $M$ is $k+1\ge2$, take $A=\{M=k+1\}$. Set $M$ to zero outside $S_k$ and cap it at $k$ inside. Smaller positive values already lie in $S_k$. By \eqref{peel} the integral does not decrease. The new function retains monotonicity and the support constraint. Iterate downwards to bound the integral by $|S_1|=H_{s+1}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bhthm}]
Assume first $a(s+1)<b_0$ with $b_0<1$ sufficiently small for Proposition~\ref{bad}. Use weights $1/n$ on the nulls. For the candidates \eqref{oracle}, with $|S|=k$, fix the choices $T,H^+,\delta$ before introducing $x$. Given $x$, retain only $k/(k+j)\ge x$. Write $x_0=1/(s+1)$ and $b_x=a/\max(x,x_0)$. Since $k/(k+j)\ge x_0$ as well, all retained candidates satisfy $u\le b_x r_S$. Write $E_x^+$ and $\delta_*(G,x)$ for their enlarged union and maximal defect. For each $i$, let $M_i$ be the largest $k$ among retained candidates satisfying \eqref{eligible}, with empty maximum zero. By \eqref{allocation} and Proposition~\ref{bad},
\[
 \ind_{\{\FDP\ge x\}}\le\ind_{E_x^+}\le\sum_i\frac{\ind_{\{M_i>0\}}}{M_i}
 +4\delta_*(G,x),\qquad \E\delta_*(G,x)\le C b_x\Delta(b_x).
\]
Condition on the orthogonal complement for $i$ and on its sign in the two-sided case. Parametrize by $u'=P_i/\tau$. Then $M_i(u',x)$ is nonincreasing in $u'$ and also in $x$ since increasing $x$ only removes candidates. If $M_i=k>0$ then $u'\le k+j\le d_k(x)$. Extend by zero for $u'>1/\tau$. Conditional uniformity and Lemma~\ref{area} imply
\[
 \int_0^1 \E\sum_i\frac{\ind_{\{M_i>0\}}}{M_i}\dd x\le n\tau H_{s+1}.
\]
Since $B=a(s+1)$ and $K=s+1$, integration gives
\begin{align*}
 \FDR&\le aH_{s+1}+C\int_0^1 b_x\Delta(b_x)\dd x\\
 &=aH_{s+1}+Ca\left(\Delta(B)+\int_a^B\Delta(v)\frac{\dd v}{v}\right)
 \le aH_{s+1}+C'a\Delta(B).
\end{align*}
For the last bound substitute $v=By$ and use $\int_0^1 y^{-1/2}\sqrt{1+\log(1/y)}\dd y<\infty$.

If $a(s+1)\ge b_0$ then $B\ge b_0$. By \eqref{oracle}, for $x>a$ the event $\FDP\ge x$ implies Simes rejection on the nulls at level $a/x$. Using one below $a$ and Theorem~\ref{main} above gives
\[
 \FDR\le a+a\log(1/a)+Ca\int_a^1\Delta(v)\frac{\dd v}{v}
 \le a\log(1/a)+C'a .
\]
As $H_K\ge\log(K+1)\ge\log(b_0/a)$, this suffices.

For the lower bound use independent Gaussian nulls. Let $U$ be the smallest of their independent uniform $p$-values. For $(j-1)\tau<U\le j\tau$, $1\le j\le K$, assign $j-1$ alternative $p$-values zero and all others one. Outside these intervals set every alternative to one. This is the minimum-null construction as in \cite{su}. BH rejects at least these $j$ hypotheses, and any extra rejection must be a null. Thus $\FDP\ge1/j$. The interval has probability at least $a(1-ja)$ since $U$ has density $n(1-u)^{n-1}\ge n(1-nj\tau)$ there. Summation gives the lower bound.

If $K$ stays bounded then eventually $B=aK\to0$ since $a\le q$. If $K\to\infty$ both relative errors are at most $C/H_K$. Taking subsequences proves uniformity. Finally $aH_K\le a\log(1/a)+a\le q\log(1/q)+q$. For the lower bound take $s=\lceil1/q\rceil$ and $n=\lceil q^{-2}\rceil$, so $a=q(1+O(q))$, $K\sim1/q$ and $a^2K=O(q)$.
\end{proof}

For a composite one-sided null, moving the mean into the null increases its $p$-value pointwise under the same noise. Replacing such values by their boundary versions in the necessary event \eqref{oracle} preserves the upper bound, without a monotonicity assumption on the FDP itself. All density arguments use only one- or two-dimensional nondegenerate projections. The cases of perfect correlation were separated explicitly. The proof does not optimize the universal constant or establish optimality of the remainder exponent.

\paragraph{Supplement.}
The optional script \texttt{simes\_area.py} verifies the arithmetic constants and maximizes the discrete area functional on 30 small grids. No finite grid check is used as a premise of the proof.
\section*{Contribution and use of AI}
Wentao Meng is the human contributor. OpenAI Codex was used extensively for mathematical reasoning, computational checks and manuscript preparation. The text is primarily AI-generated. Human checking and understanding cover parts of the work. No external peer review or formal verification is claimed.
\end{document}